\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sharp deviation inequalities on a flat open M\"obius band},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\title{Sharp deviation inequalities on a flat open M\"obius band}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par
     \vskip 6pt}
  \endgroup}
\makeatother
\date{}
\begin{document}
\begin{abstract}
We determine the maximum symmetric difference from a fixed central band among sets of prescribed area and perimeter budget in a flat open M\"obius band. We also give the exact geodesic convexity threshold for metric disks, and a sharp piecewise estimate for the absolute integral of mean-zero periodic Lipschitz graphs under a length constraint.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
The isoperimetric problem relates the area of a region to the least perimeter compatible with it. On a complete flat surface, global topology can change the nature of perimeter minimizers even though the local metric is Euclidean. In particular, closed essential curves compete with contractible circles, and the resulting transition between disks and bands raises quantitative questions about nearly minimizing sets. Ritor\'e's classification \cite[Theorem~2.40]{Rbook} identifies the minimizers on the open flat M\"obius band. Antonelli and Pozzetta \cite{AP} study isoperimetry and the topology of minimizers on noncompact Alexandrov spaces with nonnegative curvature; their Question~1.6 asks about convex disk minimizers outside the cylinder case. The flat M\"obius band provides a natural model in which the role of topology in this question can be identified and geometric deviation bounds can be computed exactly.

For $L>0$, let $T(x,y)=(x+L,-y)$, and define the open M\"obius band and its two-sheeted orientable cover by
\[
              X_L=\R^2/\langle T\rangle,\qquad
              C_L=\R^2/\langle T^2\rangle .
\]
The deck action is free, properly discontinuous, and isometric, so $X_L$ is a complete, flat, noncompact surface without boundary. It is nonorientable, since a transverse vector changes sign along the core circle, and it is not a cylinder. Its Alexandrov curvature is bounded below by zero. The cover $C_L$ is a cylinder of circumference $2L$; area and perimeter divide by two under the covering for invariant sets.

Ritor\'e's classification \cite[Theorem~2.40]{Rbook} already gives disk and central-band minimizers, hence a negative answer to the literal disk question in \cite[Question~1.6]{AP}. We use a self-contained derivation of the known profile as the basis of a quantitative comparison. Our results give the exact geodesic convexity threshold for metric disks, and the maximal symmetric difference from a fixed central band among regions of the same area satisfying a perimeter budget. The construction includes boundaries with folds, for which single-valued graph estimates alone are insufficient. The orientable and simply connected variants of the question concern different classes of surfaces.

Write $|E|$ for the flat area and $P(E)$ for the perimeter of a finite-perimeter set $E\subset X_L$. Let $v>0$ and
\[
 B_v=\{|y|<v/(2L)\}/\langle T\rangle,\qquad
 I(v)=\min\{2\sqrt{\pi v},2L\}.
\]
For $2L\le p<4L$, choose $\theta\in[0,\pi)$ from $p=2L\theta/\sin\theta$ (continuous at zero), and put
\[
 Q_L(p)=\frac{L^2(\theta-\sin\theta\cos\theta)}{2\sin^2\theta},
 \qquad Q_L(2L)=0 .
\]

\begin{theorem}\label{thm:sharp}
The isoperimetric profile of $X_L$ is $I(v)$. For every feasible $p\ge I(v)$,
\[
 \max_{|E|=v,\,P(E)\le p}|E\triangle B_v|=
 \begin{cases}
 2v,& p\ge\min(4L,2\sqrt{\pi v}),\\
 Q_L(p),&2L\le p<\min(4L,2\sqrt{\pi v}).
 \end{cases}
\]
Both branches are attained. If $v>L^2/\pi$ is fixed, the exact leading behavior near the minimal perimeter is
\[
 \max |E\triangle B_v|
    =\frac{L^{3/2}}{\sqrt3}\sqrt{p-2L}+O_L((p-2L)^{3/2})
    \quad(p\downarrow2L).
\]
\end{theorem}

\begin{theorem}\label{thm:conv}
For a metric disk centered at the image of $(0,b)$ and of radius $0<r<L/2$, set
\begin{equation}\label{eq:rstar}
 r_*(b)^2=\min_{y\in\R}\left\{(y-b)^2+(L/4+y^2/L)^2\right\}.
\end{equation}
The open disk is geodesically convex if and only if $r\le r_*(b)$. In that case every minimizing geodesic between its interior points stays inside it; if $r>r_*(b)$, there exist two interior points whose unique minimizing geodesic leaves even the closed disk. The minimum above has the unique location solving $3y+4y^3/L^2=2b$. In particular $r_*(0)=L/4$.
\end{theorem}

Section~\ref{sec:decomp} gives the boundary decomposition and known profile. With the minimizers in hand, Section~\ref{sec:convex} determines the convexity threshold. Section~\ref{sec:arc} proves the signed-area arc inequality used in Sections~\ref{sec:upper} and~\ref{sec:attain} for the matching deviation bounds and attainment. Section~\ref{sec:graph} compares the result with a sharp estimate for periodic Lipschitz graphs (Theorem~\ref{thm:graph}), and explains the phase transition via first variation.

\section{Boundary decomposition and the known profile}\label{sec:decomp}

A finite-area, finite-perimeter set $E$ in $X_L$ can be approximated in area of symmetric difference and in perimeter by bounded smooth domains, not necessarily connected. For bounded approximants first intersect with good height strips $|y|<R$, using coarea to choose $R\to\infty$ for which the additional cut boundary length tends to zero. The area outside tends to zero. Lift the indicator to the plane and convolve with smooth compactly supported radial mollifiers. Convolution commutes with $T$, so it descends to the band. On the cylinder, translations give that the variation integral does not increase, and lower semicontinuity together with $L^1$ convergence gives convergence of the variation. Coarea then supplies regular levels in $[a,1-a]$ with perimeter at most the variation divided by $1-2a$, up to an arbitrary error. The symmetric difference is at most the $L^1$ smoothing error divided by $a$. Taking $a\downarrow0$ and smoothing error $o(a)$ yields the claimed approximants. The approximants converge both in area of symmetric difference and in perimeter, allowing passage through the continuous volume-dependent bounds in the strict range below.

For a bounded smooth domain, its boundary consists of finitely many embedded circles. Each is two-sided since it is the boundary of a domain. If its lift to the plane has displacement $T^k$, then $k$ is even: an odd power reverses orientation and cannot preserve the oriented tangent and the chosen normal frame around a boundary circle. The even deck exponent implies that its preimage in the orientable cover consists of two disjoint embedded circles, exchanged by $T$; each maps one-to-one onto the original boundary circle by a local isometry and preserves its length.

If $k=0$, the planar lift is a Jordan curve of length $l_i$ bounding a disk of area at most $l_i^2/(4\pi)$. Its disk projects injectively: translates of the boundary are disjoint; if their interiors intersect, the disks are nested, which contradicts their equal areas and distinct boundaries. If $k\ne0$, the lifted circles in $C_L$ are essential, separating its two ends. Compactifying the ends gives the sphere; the Jordan curve theorem implies each essential circle has winding number $\pm1$ on the cylinder. Thus $|k|=2$, and its length is at least $2L$. The two lifts bound a middle region in $C_L$ that projects to a band denoted $B(C)$.

The original set is the symmetric difference, up to boundaries, of all disks and bands so obtained: crossing any boundary circle switches both indicators, and the indicators agree outside a bounded region. Consequently a set without essential boundary has area at most $P(E)^2/(4\pi)$, whereas a set with essential boundary has perimeter at least $2L$. Passing through smooth approximation proves the lower profile $I(v)$. For $v\le L^2/\pi$, the radius $\sqrt{v/\pi}\le L/\pi<L/2$ guarantees the disk is embedded regardless of its center and has the flat planar perimeter; for $v\ge L^2/\pi$, the central band has perimeter $2L$. This establishes the profile $I(v)$ in Theorem~\ref{thm:sharp} (compare \cite[Theorem~2.40]{Rbook}).

\begin{lemma}\label{lem:decomp}
For a bounded smooth domain $E$ in the strict range
\begin{equation}\label{eq:strict}
 P(E)<\min(4L,2\sqrt{\pi |E|}),
\end{equation}
there is exactly one essential boundary $C$, of length $l\ge2L$. With $\tau=P(E)-l$, the associated band satisfies
\begin{equation}\label{eq:diskerror}
                 |E\triangle B(C)|\le\tau^2/(4\pi).
\end{equation}
\end{lemma}
\begin{proof}
The planar bound excludes zero essential boundary curves and the perimeter bound excludes two or more. The symmetric-difference disk decomposition gives the estimate because the sum of the disk areas is at most the square of the sum of their boundary lengths divided by $4\pi$.
\end{proof}

\section{Geodesic convexity of disks}\label{sec:convex}

\begin{proof}[Proof of Theorem~\ref{thm:conv}]
Denote by $D$ the open Euclidean disk with center $(0,b)$ and radius $r$. Its deck translates have disjoint closures. A shortest geodesic between images of $p_i=(x_i,y_i)\in D$ is a projected straight segment from $p_1$ to some $T^k p_2$. Since $2r<L$, the horizontal separation for $|k|\ge2$ exceeds $L$, whereas the direct separation is less than $2r<L$. For $k=\pm1$, the smaller squared length minus the direct squared length equals
\begin{equation}\label{eq:distance}
 L^2-2L|x_1-x_2|+4y_1y_2 .
\end{equation}
Write $y_1=b+s+z$, $y_2=b+s-z$ and $w(t)=\sqrt{r^2-t^2}$. Its second derivative satisfies $w''(t)\le-1/r$, so
\[
 |x_1-x_2|<w(s+z)+w(s-z)\le2w(s)-z^2/r.
\]
Hence \eqref{eq:distance} strictly exceeds
$L^2-4Lw(s)+4(b+s)^2+(2L/r-4)z^2$. Setting $y=b+s$ with $|s|<r$, the first three terms are nonnegative exactly when $w(y-b)\le L/4+y^2/L$. Both sides are nonnegative, so squaring gives the equivalent condition
\[
 r^2\le(y-b)^2+(L/4+y^2/L)^2.
\]
This holds by \eqref{eq:rstar} if $r\le r_*(b)$, and the final term $(2L/r-4)z^2$ is nonnegative since $r<L/2$. Only the direct segment can minimize, and it lies inside the disk. Conversely, if $r>r_*(b)$ some horizontal section at height $y$ has half-width strictly larger than $L/4+y^2/L$. Choose two points at that height with opposite horizontal coordinates whose modulus lies between the threshold and the half-width. By \eqref{eq:distance}, the nearer distinct translate yields a strictly shorter and unique segment. It joins two disjoint closed deck disks, so it must leave their union. The critical height equation comes from differentiating the strictly convex quartic.
\end{proof}

For explicit instances of the two minimizing types, take $L=1$. The central band of area one is isoperimetric and retracts to the core circle, so it is not a disk. The open disk of radius $3/10$ centered on the core is isoperimetric, since $3/10<1/\pi$. The two core points with coordinates $\pm7/25$ are inside. Their direct separation is $14/25$, whereas the unique shorter route has length $11/25$ and passes through the point at core distance $1/2$ from the center, outside the closed disk. The unique shorter geodesic establishes failure of convexity even when only one minimizing segment is required to stay inside. At the critical radius distinct minimizing segments can tie for boundary points of the closed disk; Theorem~\ref{thm:conv} gives the exact open-disk criterion.

\section{A signed-area arc inequality}\label{sec:arc}

For a rectifiable path from $(0,0)$ to $(d,0)$ let its signed area be $\int y\,dx$, closed along the horizontal baseline. Here $dx$ retains its sign. For a prescribed absolute area $m>0$ and $d>0$, choose $R>0$ and $0<\theta<\pi$ by
\[
 d=2R\sin\theta,\qquad m=R^2 A(\theta),
 \qquad A(\theta)=\theta-\sin\theta\cos\theta.
\]
Set $S_m(d)=2R\theta$ and $S_m(0)=2\sqrt{\pi m}$.
\begin{lemma}\label{lem:arc}
Every such path of displacement $d\in\R$ and absolute signed area $m$ has length at least $S_m(|d|)$. The function $S_m$ is strictly convex on $[0,\infty)$, $|S_m'|\le1$, and is increasing in $m$ for fixed positive $d$.
\end{lemma}
\begin{proof}
For a closed rectifiable path of length $\ell>0$ parametrized by arc length, subtract the arc-length mean of its position. Then $\int_0^\ell(x'^2+y'^2)=\ell$ and periodic Wirtinger gives $\int_0^\ell(x^2+y^2)\le\ell^3/(4\pi^2)$. Cauchy--Schwarz applied to $\tfrac12\int(yx'-xy')$ bounds its absolute signed area by $\ell^2/(4\pi)$. For positive $d,m$ (reflections change the signs when needed), append the complementary arc of the circle of radius $R$ to the path. Its total signed area is $\pi R^2$ by construction, so its length is at least $2\pi R$. Since the signed inequality applies to arbitrary rectifiable loops, subtracting the complementary length yields the bound for all $0<\theta<\pi$, including major arcs and self-intersections. For $d=0$ apply the closed-curve inequality directly. At fixed $m$,
\[
 d=2\sqrt m\sin\theta/\sqrt{A(\theta)},\qquad
 S_m(d)=2\sqrt m\theta/\sqrt{A(\theta)} .
\]
The derivative of $d$ is $2\sqrt m(\theta\cos\theta-\sin\theta)/A^{3/2}<0$, and $d$ decreases from infinity to zero. Division of derivatives gives $S_m'(d)=\cos\theta$, which increases with $d$. With $d$ fixed, the area and length both increase strictly with $\theta$ in the defining equations, proving the last assertion.
\end{proof}

\begin{lemma}\label{lem:balance}
For a periodic rectifiable curve of displacement $(2L,0)$ and length $l<4L$, suppose
\[
 \int(y-a)\,dx=0,\qquad
 m=\int(y-a)_+\,dx=\int(a-y)_+\,dx\ge0 .
\]
Then $2m\le Q_L(l)$, and $Q_L'(l)=L/(2\sin\theta)\ge L/2$ for $2L<l<4L$.
\end{lemma}
\begin{proof}
For positive $m$, there is a baseline crossing; start the period there. With arc-length parameter $s$, form paths with coordinates
\[
 X_+(s)=\int_0^s\!\mathbf1_{y\ge a}x'\,dr,\quad
 X_-(s)=\int_0^s\!\mathbf1_{y<a}x'\,dr,\qquad
 Y_\pm(s)=(\pm(y-a))_+ .
\]
Both paths start and end on their baseline because the period begins and ends at $y=a$. Their lengths sum to $l$, since the vertical derivative is zero almost everywhere on the baseline, and their signed areas both equal $m$. Their displacements $d_+,d_-$ sum to $2L$. Lemma~\ref{lem:arc} implies $l\ge S_m(|d_+|)+S_m(|d_-|)$. If both displacements are nonnegative, convexity gives $l\ge2S_m(L)$. Since $d\mapsto S_m(|d|)$ may fail to be convex across zero, consider the opposite-sign case separately. If one is $-q<0$, the other is $2L+q$; the derivative bound and the length of a chord yield
\[
 l\ge S_m(0)-q+2L+q=2\sqrt{\pi m}+2L .
\]
Thus $m<L^2/\pi<\pi L^2/8$, the latter being the semicircle area for chord $L$. Therefore $S_m'(L)>0$. Its supporting line at $L$ and $|d_+|+|d_-|\ge2L$ again imply $l\ge2S_m(L)$. Solving $l=2S_m(L)$ for $m$ gives exactly $2m=Q_L(l)$, and monotonicity in area proves the bound. If $m=0$ the result follows from $Q_L\ge0$. Direct differentiation in $\theta$ gives the asserted derivative formula.
\end{proof}

\section{Deviation from a band: the sharp upper bound}\label{sec:upper}

Take the unique essential boundary provided by Lemma~\ref{lem:decomp} for a smooth set in the strict range \eqref{eq:strict}. Let $\Gamma$ be its upper lift, oriented to have horizontal displacement $2L$, and let $U$ denote the side below $\Gamma$ containing the lower end of the cylinder. Write $H_a=\{y<a\}$ in $C_L$. By the divergence theorem with vector fields $(0,y-a)$ and $(0,|y-a|)$, respectively,
\begin{equation}\label{eq:signed}
 \int_{C_L}(\mathbf1_U-\mathbf1_{H_a})=\int_\Gamma(y-a)\,dx,
 \qquad |U\triangle H_a|=\int_\Gamma |y-a|\,dx .
\end{equation}
For the second identity $(0,|y-a|)$ is a locally Lipschitz vector field with weak divergence $\operatorname{sign}(y-a)$, whose product with $\mathbf1_U-\mathbf1_{H_a}$ equals the absolute difference almost everywhere. One may approximate $|y-a|$ by $\sqrt{(y-a)^2+\epsilon^2}$ and pass to the limit on the compact truncated regions and their boundaries by dominated convergence. Truncating both domains at a common height below $\Gamma$ and $a$ cancels the lower flux. Here $dx$ is the oriented horizontal differential along $\Gamma$; only the vertical factor is taken in absolute value.

The lower boundary under reflection is $T(\Gamma)$, with lower region $U'=C_L\setminus T(U)$ up to the boundary. The two lifted curves are disjoint, so $U'\subset U$. For $v_0=|B(C)|$, reflection gives
\[
 2v_0=|U\setminus U'|=2\int_{C_L}(\mathbf1_U-\mathbf1_{H_0}).
\]
Hence $a=v_0/(2L)$ makes the first expression in \eqref{eq:signed} zero. The lifted bands are $U\setminus U'$ and $H_a\setminus H_{-a}$. Their symmetric difference is contained in $(U\triangle H_a)\cup(U'\triangle H_{-a})$, so upon dividing area by two,
\[
 |B(C)\triangle B_{v_0}|\le\tfrac12(|U\triangle H_a|+
 |U'\triangle H_{-a}|)=\int_\Gamma |y-a|\,dx\le Q_L(l).
\]
The last bound is Lemma~\ref{lem:balance}: the two signed half-areas agree and are nonnegative because their sum is the symmetric difference.

By \eqref{eq:diskerror} and nesting of the central bands,
$|B_{v_0}\triangle B_v|=|v-v_0|\le\tau^2/(4\pi)$, so
\[
 |E\triangle B_v|\le Q_L(l)+\tau^2/(2\pi)\le Q_L(P(E)).
\]
The second inequality follows from $\tau<2L$ and the derivative bound in Lemma~\ref{lem:balance}, since $L\tau/2\ge\tau^2/(2\pi)$. Since $P(E_k)\to P(E)$ and $|E_k|\to v$, the smooth approximants eventually satisfy \eqref{eq:strict} with $P(E_k)\ge2L$. Continuity of $Q_L$ on $[2L,4L)$ (including its value zero at $2L$), and $|B_{|E_k|}\triangle B_v|\to0$, yield the same upper bound for all finite-perimeter sets in the strict range. For a feasible budget strictly below $\min(4L,2\sqrt{\pi v})$, monotonicity gives $Q_L(P(E))\le Q_L(p)$. At and above the threshold $p=\min(4L,2\sqrt{\pi v})$ the bound $|E\triangle B_v|\le2v$ applies, including equality of the budget with the threshold.

\section{Attainment including major arcs}\label{sec:attain}

For $p\ge4L$, the region $y_0<|y|<y_0+v/(2L)$ with $y_0>v/(2L)$ projects to a region disjoint from the core band, with the same area and perimeter $4L$. If instead $2\sqrt{\pi v}\le p<4L$, take a Euclidean disk of radius $\sqrt{v/\pi}<2L/\pi<L$ far from the core. The odd deck translates are separated vertically from it, and the even translates by horizontal distance at least $2L$, so it embeds disjointly with the desired area and perimeter. This proves attainment in the first branch.

For $2L<p<\min(4L,2\sqrt{\pi v})$, let
\[
 R=\frac L{2\sin\theta},\qquad p=\frac{2L\theta}{\sin\theta},
 \quad h=\frac v{2L},\quad b=-R\cos\theta .
\]
Join $(0,0)$ to $(L,0)$ by the circular arc of radius $R$ in the upper half plane, centered at $(L/2,b)$ and of length $2R\theta$. Right-translate by $L$ and reflect in the horizontal axis for the next arc, then extend periodically. The resulting curve $\Gamma_0$ is $T$-invariant. For $\theta\le\pi/2$ it is a graph. If $\theta>\pi/2$, the arcs fold back, but $\theta<2\sin\theta\le2$ implies $R<L$. Thus same-sign arcs on successive periods do not intersect; opposite-sign arcs meet only at adjacent endpoints. Consequently this is an embedded essential cylinder circle. Translate it vertically by $\pm h$ to $\Gamma_\pm$, exchanged by the deck involution.

We verify disjointness of $\Gamma_+$ and $\Gamma_-$ and of their deviation regions, including the folded regime. A single arc has height $h_{\mathrm{arc}}=R(1-\cos\theta)$. Since $p<2\sqrt{\pi v}$, we have $2h=v/L>p^2/(4\pi L)=L\theta^2/(\pi\sin^2\theta)$, yielding
\[
 2h>\frac{L\theta^2}{\pi\sin^2\theta}>h_{\mathrm{arc}},
\]
using $(\pi/2)\sin\theta(1-\cos\theta)\le(\pi/4)\theta^2<\theta^2$. This separates deviations on vertical lines meeting only one sign of arc. A line meeting both signs away from endpoints requires $\theta>\pi/2$. Shift horizontally so the two adjacent opposite arc centers are $(0,b)$ and $(L,-b)$. A vertical line meeting both has $|x|\le R$ and $|x-L|\le R$, that is $x\in[L-R,R]$. The sum of their maximal absolute heights is bounded by
\[
 2b+\sqrt{R^2-x^2}+\sqrt{R^2-(x-L)^2}
 \le2b+2\sqrt{R^2-L^2/4}=4b.
\]
The square-root sum is concave on the indicated interval and symmetric about $L/2$, which gives the midpoint maximum.
Moreover $-\sin 2\theta\le2\theta-\pi$, and
$\theta^2-\pi(2\theta-\pi)=(\theta-\pi)^2>0$. Hence
\[
 2h>\frac{L\theta^2}{\pi\sin^2\theta}>-2L\cot\theta=4b.
\]
This separates both lifted boundaries and their modification regions on every vertical line.

The annular region of the cylinder between $\Gamma_+$ and $\Gamma_-$ descends to a set of area $v$: the two signed circular-segment volumes in each period cancel. Its perimeter is one lifted curve length $4R\theta=p$. The modifications are disjoint, so the area inequality for the band is an equality. The symmetric difference is $2R^2(\theta-\sin\theta\cos\theta)=Q_L(p)$. At $p=2L$ take $B_v$ itself. Expanding
\[
 p-2L=L\theta^2/3+O(L\theta^4),\qquad
 Q_L(p)=L^2\theta/3+O(L^2\theta^3)
\]
gives the optimal leading coefficient for fixed $v>L^2/\pi$. At the phase volume $v=L^2/\pi$, the disjoint disk already attains $2v$ at $p=2L$, which is why the square-root assertion excludes that volume. This completes the proof of Theorem~\ref{thm:sharp}.

\section{A comparison for single-valued periodic graphs}\label{sec:graph}

For comparison to the preceding folded boundaries, consider a real $2L$-periodic Lipschitz function $u$ with $\int u=0$ and $\int\sqrt{1+u'^2}\le p$ over one period.
\begin{theorem}\label{thm:graph}
For every $p\ge2L$, the supremum of $\int |u|$ is
\[
 \begin{cases}
 Q_L(p),&2L\le p\le\pi L,\\
 (L/2)(p-\pi L/2),&p\ge\pi L .
 \end{cases}
\]
\end{theorem}
\begin{proof}
For $p<\pi L$ Lemma~\ref{lem:balance} gives the upper bound, attained by the alternating minor circular arcs. The endpoint $p=\pi L$ is approached by such arcs. For the other branch exclude the zero function, concatenate horizontally all intervals of its positive set, and similarly reflect and concatenate the negative set. On each positivity interval the function vanishes at both endpoints; concatenation preserves its Lipschitz bound and continuity even for countably many intervals because their heights are bounded by the Lipschitz constant times their lengths. Attach a flat piece of length equal to the measure of the zero set. The two nonnegative graphs have zero endpoints, horizontal lengths $d_+,d_->0$ summing to $2L$, equal integrals $m$, and total arc length at most $p$. Their construction preserves length because $u'=0$ almost everywhere on the zero set. For either graph $g$ on $[0,d]$, integrate the scalar product of $(1,g')$ with the unit vector $(\sqrt{1-z^2},z)$, $z=1-2x/d$:
\[
 \int_0^d\sqrt{1+g'^2}\,dx\ge\int_0^d(\sqrt{1-z^2}+zg')\,dx
 =\pi d/4+2m/d.
\]
Summing yields $p\ge\pi L/2+4m/L$ since $1/d_++1/d_-\ge2/L$. To approach this bound take half-period graphs each of width $L$: a semicircle of radius $L/2$ raised by $\eta=(p-\pi L)/4$, plus its two vertical endpoint segments, followed by its reflected negative copy. This limit path has length $p$ and absolute integral $(L/2)(p-\pi L/2)$. Inscribe a piecewise linear graph replacing the vertical endpoint segments by steep chords from the endpoint to nearby points on the semicircle. The graphs have no greater length than the limiting path and preserve antisymmetry; their absolute integrals tend to the stated supremum. Equality in the unit-vector estimate would require $g'=z/\sqrt{1-z^2}$ almost everywhere, incompatible with a Lipschitz graph near the endpoints. Thus for $p\ge\pi L$ the displayed value is approached by Lipschitz graphs rather than attained.
\end{proof}

\begin{remark}[First variation at the transition volume]
At the transition volume $L^2/\pi$, the two isoperimetric types have distinct local parallel-volume sensitivities: the derivative of perimeter under a parallel offset, divided by perimeter, is $\pi/L$ for the disk of radius $L/\pi$, and zero for the central band. These equal the respective one-sided derivatives of the profile in the volume variable. Thus distinct isoperimetric regions of the same area realize the two one-sided slopes at this transition volume.
\end{remark}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}